\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Near-exact flow sparsifiers and the limits of contraction}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Every undirected network with $k$ terminals admits a flow sparsifier
of quality $1+\epsilon$ with size bounded in terms of $k$ and
$\epsilon$ alone. We give an explicit doubly exponential bound
independent of capacity ratios. For fixed treewidth and positive
error the size is linear in the number of terminals. In the other
direction, even at six terminals arbitrary replacement graphs
can require polynomial growth in the inverse error. With
$O(\sqrt{\log(1/\epsilon)})$ terminals even storing congestion
estimates requires nearly $\epsilon^{-2}$ bits, up to logarithmic
factors, on some simple unweighted inputs. The upper
bound assigns a distribution to each vertex and a separate coupling
to each edge. For every finite budget depending on $k$, mixtures of
contractions within that budget can lose a factor of order at least
$\sqrt{\log k/\log\log k}$. Even local simulations on reweighted
graphs can require large supports.

\end{abstract}

\section{How many vertices must survive?}

Fix a finite undirected graph \(G\) with positive edge capacities and \(k\) designated terminals. A demand assigns a nonnegative amount to each unordered terminal pair. It is feasible if these amounts can be sent along paths, splitting them as needed, without exceeding any capacity. Other terminals may occur inside a path.

A flow sparsifier \(H\) has the same terminals and may have new auxiliary vertices. Every feasible demand in \(G\) must remain feasible in \(H\). Its quality is the least factor by which all demands feasible in \(H\) must be divided to make them feasible in \(G\).

\begin{statementblock}{Theorem}{existence}{Near-exact flow sparsifiers}

For \(k\ge2\) and \(0<\epsilon\le1\), every such \(G\) admits a flow sparsifier of quality at most \(1+\epsilon\) with at most

\[                     (Ck/\epsilon)^{k(C/\sqrt\epsilon)^{\binom{k}{2}-1}}\]

vertices for an absolute \(C\). Rational inputs admit a deterministic construction by rational arithmetic and linear programming.

\prooflink{existence}{Proof}\end{statementblock}

The bound answers the existence question for positive error. Its size makes it impractical. At six terminals we also show that the size has to grow at least polynomially in inverse error. Neither result determines the optimal quality without auxiliary vertices.

Consider three vertices, each represented by a fair bit. Each edge of their triangle can require opposite bits at its ends. All three couplings have the correct marginals, although no single assignment satisfies all three edges. A path needs only successive couplings. This lets us preserve flows without committing to a partition.

\subsection{What every contraction loses}\label{what-every-contraction-loses}

A contraction partitions the vertices into parts containing at most one terminal each, collapses the parts and sums parallel capacities. It preserves every feasible demand. In a mixture, scale the contracted graphs by nonnegative weights summing to one and superpose them at their terminals. We also allow further identifications of auxiliary vertices between summands. Terminals remain distinct.

\begin{statementblock}{Theorem}{budget}{Every finite budget}

For all large \(k\) and integers \(L\ge k\), put \(D=\log k/\log\log k\). An explicit connected rationally weighted graph of maximum degree three with \(k\) terminals and at most \(L^{O(D)}\) vertices forces flow quality \(\Omega(\sqrt D)\) on every convex combination of contractions to at most \(L\) vertices. The size cap applies to each summand.

\prooflink{budget}{Proof}\end{statementblock}

\href{https://arxiv.org/pdf/2602.12645\#page=4}{Chen, Tan and Yang, Theorem 1} give exponent about \(0.301\) up to an arbitrarily small loss for a particular \(k^{1+o(1)}\) budget. Their expander has bounded degree. Here the budget can be arbitrary and the quality obstruction is larger. The input can be much larger too, and the degree reduction uses nonuniform capacities. General replacement graphs remain outside this argument.

Andoni, Gupta and Krauthgamer~\cite{agk} asked whether every
network has a near-exact replacement of bounded size.
Krauthgamer and Mosenzon~\cite{km} ruled out zero error even for
six terminals. Chen and Tan~\cite{ct} identified the six-terminal
obstruction for near-exact contraction. Chen, Tan and Yang~\cite{cty}
proved a growing loss for near-linear budgets.

We use the local coupling principle of Charikar, Leighton, Li and
Moitra~\cite[Theorem 7]{cllm}. We construct a finite set of
representatives for many prices at once. The last section shows
why even reweighted graphs can require many representatives
per input vertex.

The number of price tests has the classical convex approximation
exponent~\cite{nnr}. Here the tests come from explicit spherical
directions using linear optimization over demands. We apply the
treewidth reduction of Das, Kumar and Vaz~\cite[Theorem 5.1]{dkv}
and use the tradeoff path of Krauthgamer and
Mosenzon~\cite[Proposition 1.5]{km} for the accuracy lower bound.

For congestion queries alone, Andoni, Gupta and Krauthgamer
already gave a sketch~\cite[Theorem 3.2]{agk}. We count the
additional bits beyond the single-pair capacities in the upper
bound. The lower bounds charge the whole message, even when
the input has unit capacities.

\section{One graph for many terminal prices}\label{sec:1}

\begin{namedproof}{Theorem}{existence}{Proof}

Work on a connected component with at least two terminals. Put \(d=\binom{k}{2}\) and \(\eta=\epsilon/100\). We need a finite list of tests for reverse routing and a way of passing all of them at once.

\subsection{Testing by terminal prices}\label{testing-by-terminal-prices}

Give terminal pairs nonnegative prices \(p\). Write \(V_G(p)\) for the maximum value \(p\cdot D\) of a feasible demand. The path packing linear program has one variable per simple terminal path. Its dual minimizes \(\sum_e c_e\ell_e\) over nonnegative lengths making every terminal path at least as long as its pair price. Likewise the least congestion \(\rho_G(D)\) equals

\[ \max_{\ell\ge0,\ \sum c_e\ell_e\le1}
          \sum_{a<b}D_{ab}\operatorname{dist}_\ell(a,b).\]

Thus testing terminal pseudometrics \(p\) with \(V_G(p)\le1\) suffices.

For such a pseudometric put terminal \(a\) at the row \((p_{ab})_b\) in maximum norm. The least sum of capacity times edge distance over placements of the remaining vertices equals \(V_G(p)\). Indeed any placement gives feasible lengths. Conversely take dual lengths and extend each terminal coordinate by the minimum of its prescribed values plus shortest path distance. This extension is nonexpansive and agrees on the terminals. The argument works for any isometric placement of the prescribed points in a maximum norm space, and coordinates can be clipped to their original ranges.

\subsection{A small list from tight demand and price pairs}\label{a-small-list-from-tight-demand-and-price-pairs}

Every demand \(D\) of congestion one has a terminal pseudometric \(p\) with \(V_G(p)=p\cdot D=1\), by the length formula. We seek \(M\) pseudometrics \(p_i\) with \(V_G(p_i)\le1\) such that every such \(D\) satisfies \(p_i\cdot D\ge1-2\eta\) for some \(i\).

Each product of a price and a demand coordinate is a contribution to the optimal value. Take square roots to obtain the unit vector \(z_j=\sqrt{p_j D_j}\), where \(j\) indexes terminal pairs. For another tight pair \(p',D'\),

\[         \langle z,z'\rangle^2\le(p'\cdot D)(p\cdot D')
                                    \le p'\cdot D .\]

Thus an error of order \(\sqrt\eta\) on the sphere costs only order \(\eta\) in the objective. We next realize approximate pairs from a fixed spherical net by linear programs.

Take \(R=\lceil4\sqrt{d/\eta}\rceil\). Enumerate positive integer vectors \(b\) with Euclidean norm between \(R\) and \(R+\sqrt d\). The vectors \(b/|b|\) form a \(\sqrt\eta\)-net in the nonnegative unit sphere. Round \(Rz\) up in each coordinate, using one at zero, and normalize. The distance is at most \(2\sqrt d/R\). Unit cubes centered at the integer vectors have disjoint interiors in the shell of radii \(R-\sqrt d\) and \(R+2\sqrt d\). By the mean value theorem and the unit ball volume bound \((C/\sqrt d)^d\), their number satisfies

\[                      M\le(C/\sqrt\epsilon)^{d-1}\]

for \(d>1\). In dimension one keep just the unique direction.

\subsection{Finding prices for a given direction}\label{finding-prices-for-a-given-direction}

Fix one net vector, set \(\alpha_j=b_j^2/|b|^2\) and \(\alpha_*=\min_j\alpha_j\gtrsim\eta/d\). Start with the feasible demand \(X_j=\kappa_j/d\) where \(\kappa_j\) is the maximum single-pair flow. Set \(u_j=\alpha_j/X_j\). We want \(V_G(u)\le1+\eta\). If this fails, take a maximizing feasible demand \(Y\) and replace \(X\) by \((1-t)X+tY\) with \(t=\eta\alpha_*/16\). Recompute \(u\) and repeat.

To see progress, consider \(\sum_j\alpha_j\log X_j\). Its initial gap to the maximum is at most \(\log d\). The gain in one step is at least

\[ \log(1-t)+\alpha_*\log\left(1+
             \frac{t(1+\eta)}{(1-t)\alpha_*}\right)
       \ge t\eta/2 .\]

Indeed for a fixed sum \(\sum_j\alpha_jY_j/X_j\), concavity gives the smallest gain when that sum is concentrated in one coordinate. The worst such coordinate has the smallest weight, since \(a\log(1+c/a)\) increases with \(a\). The last inequality follows from \(\log(1+v)\ge v-v^2/2\) and \(\log(1-t)\ge-t-t^2\). This needs \(O(d\eta^{-3}\log(ed))\) linear programs per direction.

At termination take a shortest path metric from optimal dual lengths for \(u\) and divide by \(1+\eta\). This gives a test \(p_i\) dominating \(u/(1+\eta)\) with \(V_G(p_i)\le1\). Given \(D,p,z\) as above, take the nearest net direction. By Cauchy-Schwarz,

\[ (1+\eta)p_i\cdot D\ge u\cdot D
 \ge (u\cdot D)(p\cdot X)\ge\langle b/|b|,z\rangle^2\ge1-\eta.\]

This proves coverage. Therefore it suffices to make \(V_H(p_i)\le1+10\eta\). If \(D\) feasible in \(H\) has positive congestion \(c\) in \(G\), apply coverage to \(D/c\) to get \(c\le(1+10\eta)/(1-2\eta)\le1+\epsilon\).

\subsection{Storing answers without storing a graph}\label{storing-answers-without-storing-a-graph}

If we only want to answer congestion queries, we can stop here. Store the \(d\) single-pair capacities \(\kappa_j\) exactly. For each test store the integers \(\lfloor d\kappa_j p_{ij}/\eta\rfloor\). Since \(\kappa_j p_{ij}\le1\), the additional cost in bits is at most \(dM\lceil\log_2(1+d/\eta)\rceil\). Decode by dividing by \(d\kappa_j/\eta\) and return the largest dot product with the query. Each coordinate of a unit-congestion demand is at most \(\kappa_j\), so rounding loses at most \(\eta\). The answer lies between \((1-3\eta)\rho_G(D)\) and \(\rho_G(D)\). For disconnected inputs store the terminal partition, reject positive demands between components and take the largest answer over components. The query scans the whole table.

\subsection{Rounding without a minimum separation}\label{rounding-without-a-minimum-separation}

The key step concerns any nonempty set \(T\) of at most \(k\) points in \(\mathbb R^k\) with maximum norm. We will assign each point \(z\) a distribution \(\nu_z\) on one common list of at most \((C k^2/\eta^3)^k\) points. Each \(t\in T\) gets the point mass at \(t\). For every pair \(z,z'\) the laws admit a coupling with expected distance at most \((1+10\eta)\|z-z'\|_\infty\).

A single mesh could have arbitrarily many cells between the closest and farthest prescribed distances. Instead use a different mesh in every gap between consecutive prescribed scalar values. To keep the rounding cost small even near a long gap, first make the rounding constant near each end of the gap.

Specifically, let \(d_z=\operatorname{dist}(z,T)\) and start with the uniform law on the cube of radius \(\eta d_z\) centered at \(z\). At radius zero take the point mass. Apply the following operations separately in each coordinate.

\begin{itemize}
\tightlist
\item
  Clip to the range of the corresponding coordinates of \(T\).
\item
  On each gap of length \(g\) map the outer fractions \(\eta\) to the respective endpoints. Map the middle linearly onto the gap.
\item
  Round to the nearest of \(\lceil k/\eta^3\rceil\) equal subdivisions of that gap, retaining the endpoints. Break ties to the left.
\end{itemize}

The first two operations define a \((1-2\eta)^{-1}\)-Lipschitz map. They fix the prescribed coordinates, as does rounding. Counting grid points gives the stated bound.

Write \(u=\|z-z'\|_\infty\) and \(R=\max(d_z,d_{z'})\). A common uniform vector in the unit cube couples the two initial laws with cost at most \((1+\eta)u\). If \(R=0\) we are done. Otherwise the mass left in either law after canceling their common part is at most \(k(1+\eta)u/(\eta R)\). Indeed the overlap contains the cube about the larger center of radius \((\eta R-(1+\eta)u)_+\) when positive, with common density at least the density on the larger cube.

We can transport the residual measures at no increase in total cost. For finite measures on a finite grid this follows by deleting cycles and shortcutting transshipment paths, using the triangle inequality. For the two cubes, round both measures to a common mesh of width tending to zero before canceling the prescribed common part. Lift the residual plan back inside each cell. The cost error tends to zero and the common mass stays fixed.

Now apply the coordinate maps. Any coordinate changed by the last rounding came from the middle of a gap with \(\eta g\le(1+\eta)R\), since the noisy point lies within that distance of some prescribed point. Thus rounding moves each residual point by at most \((1+\eta)\eta^2 R/k\). The common part rounds identically. The expected cost is at most

\[ \left(\frac{1+\eta}{1-2\eta}+2(1+\eta)^2\eta\right)u
             \le(1+10\eta)u.\]

Finite transport attains its minimum. The probabilities are rational for rational data, by intersecting scalar intervals.

\subsection{Coupling the tests}\label{coupling-the-tests}

The tests separate every terminal pair, since coverage applies to the maximum flow for that pair alone. For each of the \(M\) tests take an optimal placement \(f_i\) of \(G\) and apply the rounding with its terminal rows as \(T\). Assign vertex \(x\) the product law \(\mu_x\) of all \(M\) resulting laws. The product grid is the output vertex set. Terminal laws are point masses at distinct tuples.

For edge \(xy\) take the product of all \(M\) optimal couplings. Between any two distinct tuples add capacity \(c_{xy}\) times their coupled mass, summing both orientations for an undirected edge. Add parallel capacities and ignore loops.

Send each original path along sampled tuples, using the conditional law of the next tuple given the current one and transposing the coupling when traversing an edge backwards. Induction gives exactly the specified marginal at each visit. The path starts and ends at the required terminals. Splitting over its realizations respects the new capacities by construction.

In the other direction project every tuple onto coordinate block \(i\). This placement has cost at most \((1+10\eta)V_G(p_i)\). It proves the required price bound for every test. The same argument applies to separate components. Discard those without terminals and replace each one-terminal component by its terminal. There are at most \(k\) relevant components. The rounding grid has at most \((C k^2/\eta^3)^k\) points per test. Taking its \(M\)th power and using the shell bound gives the claimed size after increasing the absolute constant. For \(k=2\) simply use a single edge of capacity equal to the maximum flow. All optimization steps are finite linear programs with rational data when the input and error are rational.\end{namedproof}

\section{Linear size at fixed treewidth}\label{sec:2}

Write \(S(k,\epsilon)\) for the upper bound just proved. A graph of treewidth \(w\) admits quality \(1+\epsilon\) with at most \(O(k) S(2w+2,\epsilon)\) vertices. Here is the decomposition argument of \href{https://arxiv.org/pdf/2407.09433\#page=14}{Das, Kumar and Vaz, Theorem 5.1} with a harmless change in bag size.

Root a tree decomposition with bags of size at most \(w+1\). Mark a bag containing each terminal, the root, and all lowest common ancestors of marked bags. There are \(O(k)\) marks since each extra branching node joins at least two subtrees. Assign every edge to one bag containing its ends.

Keep the edges of each marked bag as one piece. Each connected component of unmarked bags touches one or two marks. Three would force a marked branching node inside. Group components with the same adjacent marks into one piece. There are \(O(k)\) groups since each adjacent pair is an edge of the tree on the marks. Use the adjacent marked bags as terminals of each group, and the bag itself for each marked piece. A vertex shared by pieces, or a terminal in a piece, belongs to its prescribed interface because the bags containing a vertex form a connected subtree.

Replace each piece separately and glue at the interfaces. Splitting paths at changes of piece proves both routing directions with a single loss, since the pieces have disjoint edge budgets.

\section{How many vertices does small error force?}\label{sec:3}

Even with six terminals the size must grow polynomially in the inverse error. The example adapts the tradeoff path of \href{https://arxiv.org/pdf/2207.07363\#page=9}{Krauthgamer and Mosenzon, Proposition 1.5}. Each path produces a corner in the graph of maximum routable value against one terminal price. By varying the other prices we can separate many corners even when they coincide in a single test.

\begin{statementblock}{Theorem}{accuracy}{Unrestricted replacements}

Let \(h,m\ge2\) be integers and set \(d=\binom h2\), \(U=4dm\). For each \(1\le N\le m^d\) some graph on \(2h+2\) terminals needs at least

\[        c\sqrt{N/\log(NU)}\quad\text{vertices at quality}\quad
        1+\epsilon,\qquad
        0<\epsilon\le\frac{c}{\sqrt{Nd}\,U^{5/2}}\]

for an absolute \(c>0\). Output capacities and topology are unrestricted. Deleting the input terminals leaves a disjoint union of paths.

\prooflink{accuracy}{Proof}\end{statementblock}

For fixed \(h\), take \(N=m^d\) and \(m\) a sufficiently small constant depending on \(h\) times \(\epsilon^{-2/(d+5)}\), rounded down. The lower bound for small error is

\[          \Omega_h\left(\frac{\epsilon^{-d/(d+5)}}
                                   {\sqrt{\log(1/\epsilon)}}\right).\]

The exponent is \(1/6\) for six terminals and tends to one as \(h\) grows. For six terminals the examples have treewidth at most seven. Indeed use a bag for each path edge containing its endpoints and all terminals and concatenate the paths of bags. Taking disjoint copies thus multiplies the lower bound by \(\lfloor k/6\rfloor\) at the same width. A replacement cannot connect terminals from different components, since any such path would allow positive demand between them.

\subsection{A path with a prescribed change of slope}\label{a-path-with-a-prescribed-change-of-slope}

\begin{namedproof}{Theorem}{accuracy}{Proof}

Use a top terminal \(T_i\) and a bottom terminal \(B_i\) for each state \(1\le i\le h\), and two more terminals \(P,Q\). For \(a\in\{1,\ldots,m\}^d\) form an Euler circuit starting at state one with \(2a_{ij}\) edges of each unordered type \(ij\). Open it into a path from \(P\) to \(Q\) with a fresh internal vertex at each intermediate visit. Both endpoints have state one.

For each step of type \(ij\) put capacity two on that path edge and add capacity two between \(T_i,T_j\). Join its endpoint of state \(i\) to \(T_i,B_i\) with unit capacity each and do likewise at \(j\). Capacities add across steps.

Choose \(\lambda\in[1,2]^d\) and \(0\le t\le2U\). Use symmetric prices with \(\lambda_{ii}=0\). Price \(T_iT_j\) at \(\lambda_{ij}\) and all other distinct pairs among the \(T\) and \(B\) terminals at \(2U+\lambda_{ij}\). Price \(PQ\) at \(t\). From either \(P\) or \(Q\) to \(T_i,B_i\) use \(U+\lambda_{1i}\). This adds the state metric to a pseudometric in which the tops coincide, the bottoms are at distance \(2U\) from each other and the tops, and \(P,Q\) are at distance \(U\) from all tops and bottoms.

Write \(V_a\) for the largest price-weighted feasible demand. Then

\[ V_a(\lambda,t)=4\sum_{i<j}a_{ij}(2U+\lambda_{ij})
                          +2\max(t,2a\cdot\lambda).\]

For the upper bound give each unit link length \(U\) and each direct top edge and path step of type \(ij\) length \(\lambda_{ij}\). Increase the path lengths if necessary to make their sum at least \(t\), adding exactly the shortfall. Each route pays for its change of state. Routes from the path to the tops need one unit link, from the bottoms to the tops or other bottoms at least two. A \(PQ\) route avoiding the full path uses at least two links. Thus these lengths dominate the prices and their total cost is the displayed value.

For equality every step sends one unit each from \(B_i\) to \(T_j\) and \(B_j\) to \(T_i\). If \(t\le2a\cdot\lambda\), use the step itself in both directions and send two top-to-top units directly. Otherwise each bottom first reaches its own top through its endpoint and then uses the direct edge. This frees the entire path for two units from \(P\) to \(Q\).

\subsection{Separating the paths}\label{separating-the-paths}

Take any \(N\) distinct vectors \(a\). For binary strings \(b\) on this list superpose \(1+b_a\) copies of each graph, identifying just the terminals. Values add exactly. Split any routing at terminal visits and use the triangle inequality for the prices.

Choose \(2^{\Omega(N)}\) strings at pairwise Hamming distance at least \(N/4\) by greedy deletion of Hamming balls. Compare two strings and write \(\Delta\) for the difference of their values and \(z_a\) for their bit differences. The second difference in \(t\) with step \(\delta=1/8\) removes the affine part and gives

\[ F(t)=\Delta(t+\delta)-2\Delta(t)+\Delta(t-\delta)
       =2\sum_a z_a(\delta-|t-2a\cdot\lambda|)_+ .\]

All tents lie inside \([\delta,2U-\delta]\) since their centers belong to \([2d,U]\). Extend \(F\) by zero to \([0,2U]\).

For integer \(j\) with \(r=j/(2U)\) in \([1,1+1/d]\), the integral of \(F(t)e^{-2\pi irt}\) is

\[  2\left(\frac{\sin(\pi r\delta)}{\pi r}\right)^2
            \sum_a z_a e^{-4\pi ir a\cdot\lambda}.\]

The prefactor is bounded below. The exponentials are orthogonal in \(\lambda\) on \([1,1+1/r]^d\), of volume \(r^{-d}\ge e^{-1}\). Hence the squared integral averaged over \([1,2]^d\) is at least \(cN\) for every such frequency. Bessel\textquotesingle s inequality in \(t\) bounds the sum of squared integrals by \(2U\int_0^{2U}|F(t)|^2\,dt\). There are at least \(2U/d\) frequencies. Since \(\sup|F|\le4\sup|\Delta|\), this gives

\[            \sup_{\lambda,t}|\Delta|\gtrsim\sqrt{N/(dU)} .\]

\subsection{Counting real-capacity outputs}\label{counting-real-capacity-outputs}

Total input capacity is at most \(8NU\) and prices are at most \(3U\). Thus any replacement of the stated quality approximates all values to additive error at most \(24\epsilon NU^2\). This is below a quarter of the separation for small enough \(c\).

Suppose every input has a replacement on at most \(n\) vertices. Fix the terminal labels, pad with isolated vertices and merge parallel edges. Every feasible demand in the replacement has total mass at most \(16NU\), so capping capacities there is harmless by using simple paths. Round capacities down to multiples of \(c'\sqrt{N/(dU)}/(Un^2)\) for a small absolute \(c'>0\). For each test discard flow on overloaded edges successively, removing at most one mesh unit per edge. The value drops by less than another quarter of the separation. Hence all rounded graphs remain distinct. For \(n\le N\) each capacity uses \(O(\log(NU))\) bits, forcing \(n^2\log(NU)\gtrsim N\). Larger \(n\) already satisfies the conclusion.\end{namedproof}

\subsection{What any congestion sketch must remember}\label{what-any-congestion-sketch-must-remember}

Suppose a message allows a decoder to estimate the least congestion for an integer demand of total mass at most \(8NU\), within a factor \(1+\epsilon\) in either direction. The message may describe any data structure. For the family above it needs \(\Omega(N)\) bits if all answers must be correct simultaneously with probability at least \(2/3\), even with shared randomness.

Indeed, the displayed routings attaining the price tests are integral. Two graphs with the same correct answers could route each other\textquotesingle s maximizing demands after division by \((1+\epsilon)^2\). Since each value is at most \(24NU^2\), their difference would be \(O(\epsilon NU^2)\), contradicting separation. Fixing all random coins preserves success on at least two thirds of the code, so these graphs need distinct messages.

For success probability \(2/3\) on each query separately, take the median of \(O(h^2\log(NU))\) independent answers. A binomial tail bound and a union bound over at most \((1+8NU)^{\binom{2h+2}{2}}\) queries recover simultaneous success. Thus the per-query guarantee still requires \(\Omega(N/(h^2\log(NU)))\) bits of storage.

The same counting proof forces \(\Omega(N/\log(NU))\) edges for graph replacements. With at most \(N\) edges discard isolated nonterminals. There are at most \(2N+2h+2\) remaining vertices, so endpoints and the rounded capacities above take \(O(\log(NU))\) bits per edge. More than \(N\) edges already suffice for the bound.

\subsection{A binary family for small error}\label{a-binary-family-for-small-error}

Only \(O(\sqrt{\log(1/\epsilon)})\) terminals suffice to force nearly quadratic storage in inverse error. Write \(B=\log(1/\epsilon)\). For small \(\epsilon\) simultaneous answers require \(\Omega(\epsilon^{-2}/B^5)\) bits. Even the per-query guarantee requires \(\Omega(\epsilon^{-2}/B^7)\) bits. Graph replacements need \(\Omega(\epsilon^{-2}/B^6)\) edges and \(\Omega(\epsilon^{-1}/B^3)\) vertices.

Let \(b=2l+1\) be odd, \(m=2\), \(N=2^b\) and choose the smallest \(h\) with \(d\ge2b\), so \(U=8d=O(b)\). For each sign vector \(x\) of length \(b\) use paired entries \(((3+x_j)/2,(3-x_j)/2)\) of \(a\). Make \(\lambda\) from signs \(y\) in the same way, setting unused entries of both vectors to one. Then

\[           2a\cdot\lambda=9b+2(d-2b)+\langle x,y\rangle.\]

Take \(t=9b+2(d-2b)+1\). Only tents centered exactly at \(t\) contribute. Thus \(F(t)/(2\delta)\) as a vector in \(y\) is \(Kz\), where \(K_{yx}=\mathbf1_{\langle x,y\rangle=1}\).

The characters \(\prod_{i\in J}x_i\) form an orthogonal eigenbasis. For \(j=|J|\) the eigenvalue is

\[ \binom bl\,\frac{(-1)^{\lfloor j/2\rfloor}
                    \binom l{\lfloor j/2\rfloor}}{\binom bj}.\]

Indeed multiply the signs coordinatewise by \(y\) and average the character over the layer of \(l\) negatives. Summing over \(J\) gives the coefficient of degree \(j\) in \((1+u)(1-u^2)^l\) on each word. For \(j=2v\) the ratio of successive absolute eigenvalues is \((2v+1)/(2l+1-2v)\). The smallest is therefore at a middle index and is at least \(c\sqrt{N/b}\) by Stirling\textquotesingle s formula. Complementing \(J\) preserves absolute values and handles odd \(j\).

Since \(\|z\|_2\ge\sqrt N/2\), some query has \(|F(t)|\gtrsim\sqrt{N/b}\). The counting arguments now work when \(\epsilon\le c N^{-1/2}b^{-5/2}\). Taking the largest such odd \(b\) gives \(b\asymp B\) and \(N\asymp\epsilon^{-2}/B^5\). These bounds allow simple unweighted inputs. Replace each unit of capacity by its own two-edge path. The new internal vertices have degree two, so the feasible demands are unchanged.

\section{Why a finite list of labels matters}\label{sec:4}

\begin{namedproof}{Theorem}{budget}{Proof}

Give terminal pairs prices equal to their maximum norm distances in a cube. We use the placement duality from the preceding section.

A placement on a contraction pulls back at identical cost, using one label per part. We will build a graph that is cheap to place but expensive to place with only \(L\) labels. This separates the graphs by one price vector. The same prices work for every summand, so the demands maximizing value can be mixed even when they differ.

The cube forces a large average trace on smoothing. A gradient that spends little in Frobenius norm must then spread its mass over many singular directions. This predicts the final label from many independent Gaussian coordinates. A label with only \(L\) possible values cannot keep supplying that much information.

\subsection{Three sets of edges}\label{three-sets-of-edges}

Choose the largest integer \(n\) with \((2\lceil\sqrt n\rceil+1)^n\le k\). Taking logarithms gives \(n=\Theta(D)\). Put \(p=\lceil\sqrt n\rceil\), \(\delta=1/p\), \(T=\delta^2/16\), \(J=10^{18}\lceil\log_2 L\rceil\) and \(t_i=T2^{-i}\) for \(0\le i\le J\). Use the boundary points of the grid of spacing \(\delta\) in \([-1,1]^n\) as terminals, including the corners. There are at most \((2p+1)^n\le k\). Price pairs by maximum norm distance. Subdivide the cube into \(m^n\) equal cells of side \(h=2/m\), where \(m\) is the least multiple of \(2p\) giving \(h\le 10^{-3}t_J^2/n\). Use the centers as the other vertices. Thus \(m^n=L^{O(n)}\).

Each rule gives an edge of capacity equal to its probability divided by the indicated scale. Add capacities and discard loops. Reflect steps crossing an outer face back into the cube.

\begin{itemize}
\tightlist
\item
  From a uniform cell step by \(h\) times a uniform sign vector. Use scale \(h\).
\item
  From a uniform cell step by \(h\) in a uniform positive coordinate direction. Use scale \(h\).
\item
  Pick a uniform face and a uniform cell in its inner layer of thickness \(\delta\). Join it to the nearest grid terminal on that face, rounding tangential coordinates separately and breaking ties toward the smaller coordinate. Use scale \(\delta\).
\end{itemize}

Axis steps give connectivity. Pad to \(k\) with unit-capacity pendant edges at the all-negative corner, testing only the original terminals. Below we work before padding. The prescribed positions cost at most three.

Consider any placement into the cube fixing the terminals and taking at most \(L\) values. We show that its cost \(B\) in maximum norm is at least \(\sqrt n/100\) for large \(n\). Any metric on at most \(L\) labels dominating terminal distances admits a nonexpansive map to the cube fixing the terminals, by separate scalar extensions and clipping. Thus every contraction has maximum routable price at least \(\sqrt n/100\) by path packing duality. The original graph has maximum price at most three. Sum the maximizers with the mixture weights. Padding leaves this comparison intact.

\subsection{Keeping the degree at most three}\label{keeping-the-degree-at-most-three}

After padding, replace every vertex by a rooted binary tree with one leaf per incident edge. Use its root for the old vertex, retaining the terminal designation there, and attach the old edges at the corresponding leaves. Give each tree edge capacity equal to the sum of old capacities incident to the leaves below it. For degree one use a single point. This costs \(O(1)\) new vertices per edge. There are at most \(O((2^n+n)m^n+k)\) old edges, within the same size bound.

Copying a placement down each tree preserves its cost. Conversely, keep only the root labels. Bound the distance across an old edge by the path through its two leaves. After multiplication by capacities each tree edge is charged exactly its assigned capacity in the sum. Thus taking root labels cannot increase cost or label count. The two placement estimates, and hence the flow separation for mixtures, hold on the new graph with identical constants.

\subsection{The average gradient}\label{the-average-gradient}

Extend the cell values by constancy on each cell and reflection in the faces to a periodic function \(f\) on the torus of side four. Use normalized volume. Let \(u_t(x)=\mathbb E f(x+\sqrt t\,G)\) with \(G\) standard Gaussian. Write \(|\cdot|\) for Euclidean or Frobenius norm. For \(t_J^2\le t\le T\) we have

\[ \int |Du_t|\le W=2\sqrt n(B+10^{-3}).\]

Indeed for each sign vector \(z\) the directional second derivative in maximum norm is bounded by \(2n/t\) by differentiating the kernel. Replace \(Du_t z\) by the forward difference of step \(h\) with error at most \(10^{-3}\). Its integrated maximum norm averaged over signs is at most \(B\) by the first edges, reflection symmetry and convolution. For any matrix \(A\), \(\mathbb E_z|Az|^2=|A|^2\) and \(\mathbb E_z|Az|^4\le3|A|^4\), giving the claim by interpolation.

Also for \(t_J\le t\le T\),

\[                 \int |u_t-f|\le 4W\sqrt t .\]

At time \(2t_J^2\), telescope the Gaussian translation coordinate by coordinate. A translation by \(v\) along coordinate \(i\) crosses on average \(|v|/h\) boundaries with uniform starting cell. Reflection makes the integrated cost for a negative step equal to that for a positive one. The second edges therefore give at most \(\sqrt 2 n\sqrt n B t_J\le W\sqrt{t_J}\) in Euclidean norm. For \(s\ge 2t_J^2\), differentiation of one Gaussian factor in the convolution of two half-time kernels gives \(\int|\Delta u_s|\le\sqrt{2/s}\int |Du_{s/2}|\), using \(\mathbb E|AG|\le |A|\). Integrate \(\partial_s u_s=\Delta u_s/2\).

Assume \(B\le\sqrt n/100\). On a uniform face, the outward normal component of \(u_T\) has mean at least \(1/2\). Indeed tangential coordinates remain uniform under reflected Gaussian translation. For normal displacement at most \(\delta\) in absolute value the inward distance has subprobability density at most \(4/\delta\). The third edges therefore bound the mean error from one on this event by \(4\delta B\). The remaining error is at most \(2/16\) by the second moment. Thus the divergence theorem on the original cube gives mean trace at least \(n/2\).

Start standard Brownian motion \(X_s\) at a uniform point of the original cube, independently of its increments. For quantities invariant under reflections in the faces we may instead start uniformly on the torus. Indeed reflect each initial coordinate independently with probability one half, together with its increments. This applies to gradient norms and differences of function values. The matrix \(A_s=Du_{T-s}(X_s)\) is a martingale up to \(s_J=T-t_J\), so \(\mathbb E\operatorname{tr}A_{s_i}\ge n/2\) at each \(s_i=T-t_i\). For \(Y=f(X_T)\) and \(U_s=u_{T-s}(X_s)\) we have

\[ \mathbb E|Y-U_{s_i}|\le 10W\sqrt{t_i}.\]

Indeed insert \(u_{t_i}(X_T)\), then integrate the derivative along the straight segment from \(X_{s_i}\) to \(X_T\). In the uniform torus process each intermediate point is uniform conditionally on the Gaussian increment. Use \(\mathbb E|AG|\le|A|\) again.

\subsection{Finishing the trace bound}\label{finishing-the-trace-bound}

Write \(|A|_*\) for the sum of the singular values. More generally, suppose the cell values lie on \(M\le3^nL\) affine flats of dimension at most \(r\), where \(0\le r\le n\). Take \(r=0\) for the contraction claim. Integrate (1) below in \(b\) from \(4\sqrt{r+1}\) to infinity, using \(\mathbb E|A_{s_i}|\le W\) below this threshold. We get

\[ Jn/2\le\sum_{i<J}\mathbb E|A_{s_i}|_*
 \le 4\sqrt{r+1}JW+
 \frac{10^{15}W}{4\sqrt{r+1}}\big(\log M+n\log(enJ)\big)
 \le 5\sqrt{r+1}JW .\]

Indeed \(\log M+n\log(enJ)\le 12\lceil\log_2 L\rceil\) for large \(n\), since \(\log L\ge\log k\gtrsim n\log n\) and \((\log x)/x\) decreases for \(x>e\). This contradicts \(B\le\sqrt{n/\max(1,r)}/100\), which gives \(W\le0.022n/\sqrt{\max(1,r)}\).\end{namedproof}

\section{How often can the gradient have large nuclear norm?}\label{sec:5}

Here is a grid-independent estimate. Let \(X\) be Brownian motion in \(\mathbb R^m\) with arbitrary independent starting point. Put \(t_i=T2^{-i}\), \(s_i=T-t_i\) for \(0\le i\le J\), with \(T>0\) and \(J\ge1\). Let \(u\) be a smooth \(\mathbb R^p\)-valued solution of \(\partial_s u=-\Delta u/2\) through \(s_J\), with bounded derivatives. Write \(U_s=u(s,X_s)\), \(A_s=Du(s,X_s)\) and \(\lambda_s=|A_s|\). Suppose a random vector \(Y\) lies on the union of \(M\) fixed affine flats of dimension at most \(r\) and

\[ \mathbb E\lambda_{s_J}\le W,\qquad
 \mathbb E|Y-U_{s_i}|\le 10W\sqrt{t_i}\quad(0\le i\le J).\]

\begin{statementblock}{Theorem}{information}{Information and the singular values of a gradient}

Under these hypotheses, for \(n=\min(m,p)\) and \(b\ge4\sqrt{r+1}\),

\[ \sum_{i<J}\mathbb E\left[\lambda_{s_i}
  {\bf1}_{|A_{s_i}|_*\ge b\lambda_{s_i}}\right]
 \le \frac{10^{15}W}{b^2}\big(\log M+n\log(enJ)\big).        \tag{1}\]

\end{statementblock}

\begin{namedproof}{Theorem}{information}{Proof}

In the grid application use the periodic lift \(u(s,x)=u_{T-s}(x)\). The key is to predict the flat from a short increment but control the prediction error over a longer interval. Only the short interval is charged to information.

\subsection{Charging changes}\label{charging-changes}

Write \(dU=A\,dX\) and \(dA=\sum_j H_j\,dX_j\) by Ito\textquotesingle s formula, with \(H_j=\partial_j Du\). Where \(\lambda>0\) put \(P=A/\lambda\), \(d(P)=\sqrt{1-\|P\|_{\rm op}^2}\), \(v_j=\langle H_j,P\rangle\) and \(Q=\sum_j|H_j-v_jP|^2\). The drift of \(\lambda\) is \(Q/(2\lambda)\). Antisymmetrizing \(v_jP_{\ell i}\) in \(i,j\) by subtracting its transpose gives squared norm \(2(|v|^2-|Pv|^2)\le4Q\), since the Hessian is symmetric. Thus \(2d(P)^2|v|^2\le4Q\).

Start at norm \(w>0\) and direction \(P_0\) with \(d(P_0)\ge a>0\). Stop by any fixed later checkpoint or upon either exit

\[       |\lambda-w|=10^{-3}w,\quad |P-P_0|=10^{-3}a .\]

Conditionally on the start, \(wa^2\Pr(\text{exit})\le10^8\mathbb E(\lambda_{\rm end}-w)\). Indeed \(d\) is distance to rank at most one, so \(d(P)\ge a/2\). The stopped isometry for \(A\) uses \(\sum_j|H_j|^2\le9Q/a^2\), controlling the first exit. Project perpendicular to \(P_0\) for the second. The projected integrand has squared norm at most \(2Q+2(10^{-3}a)^2|v|^2\le3Q\), and the projected matrix at that exit has norm at least \(10^{-3}aw/2\). Use \(\mathbb E\int Q\,ds\le3w\mathbb E(\lambda_{\rm end}-w)\).

Let \(I_i\) be the conditional mutual information in nats between the index of the first flat containing \(Y\) and the next \(q=20\) steps of the path (through \(s_{i+q}\)), given its history to \(s_i\). For \(i+q\le J\) we have the aggregate estimate

\[ \sum_i\mathbb E[\lambda_{s_i} d(P_{s_i})^2 I_i]
       \le 5\cdot10^9 W\log M ,                            \tag{2}\]

with zero weights at zero norm. Work in one residue class modulo \(q\). At each checkpoint of positive weight without an active interval start the preceding stopping rule with \(a=d(P_0)\) and deadline \(s_J\). The expected sum of \(wa^2\) over starts is at most \((10^8+2)W\). Exits use disjoint increases of the submartingale \(\lambda\), and an unfinished interval costs at most twice the final norm. While active, \(\lambda d(P)^2\le2wa^2\). Conditional information sums in expectation to at most \(\log M\) per interval given its start, by telescoping posterior entropy to the first checkpoint of this class at or beyond exit, or the last available checkpoint. Multiplying by the known starting weights proves (2).

\subsection{Predicting the flat}\label{predicting-the-flat}

It suffices to consider \(b\le\sqrt n\). At a checkpoint counted in (1) of positive norm write \(w=\lambda_{s_i}\), \(P=P_{s_i}\), \(d=d(P)\) and \(t=t_i\). Set

\[ a=b/(4\sqrt n),\quad K=\lfloor b^2/(8d^2)\rfloor .\]

The singular values after the first have sum at least \(b-1\) and squared sum \(d^2\). Hence \(d\ge(b-1)/\sqrt n\ge a\) and \(2(r+1)\le K<n\). After the first \(K\) their sum is still at least \(b-1-\sqrt K d\ge b/4\), so their Euclidean norm is at least \(a\). Cap every singular value at \(a/\sqrt K\) by a contraction \(R\) on the output space, diagonal in the left singular basis. Then \(g=|RP|\ge a\), since either the first \(K\) reach the cap or the tail is unchanged. Also \(\|RP\|_{\rm op}\le g/\sqrt K\).

Take \(H=20+4\lceil\log_2(nJ)\rceil\) and suppose \(i+H\le J\). Predict with

\[ Z=RU_{s_i}+wRP(X_{s_{i+q}}-X_{s_i}).\]

Success means distance at most \(wg\sqrt t/8\) from \(Z\) to the \(R\)-image of the selected flat. Under conditional independence of the path segment and index, preserving their marginals, this has probability at most \(e^{-K/20}\). Indeed for each fixed flat project onto the normal space of its image and divide by \(wg\sqrt t\). The Gaussian displacement from the flat has covariance eigenvalues \(\mu_j\le1/K\) summing to at least \((1-2^{-q})(1-r/K)\ge1/4\). For its squared length \(V\), completing the square gives

\[ \Pr(V\le1/64)\le e^{K/128}\mathbb E e^{-KV/2}
 \le e^{K/128}\prod_j(1+K\mu_j)^{-1/2}\le e^{-K/20},\]

using \(\log(1+x)\ge x/2\) on \([0,1]\). Consequently

\[  1\le 5000 I_i/K +100\Pr(\text{failure}\mid\text{history}).\]

Indeed for true success above \(0.99\), binary relative entropy gives \(I_i\ge0.99K/20-\log 2\) if \(K\ge40\). For \(2\le K<40\), Pinsker gives \(I_i\ge2(0.99-e^{-2/20})^2\).

Use the stopping rule with this \(a\) through \(s_{i+H}\). Count every exit as failure. Without exit the error \(RU_{s_{i+H}}-Z\) equals the stochastic integral stopped by that rule with integrand \(RA_s-wRP\) up to \(s_{i+q}\) and \(RA_s\) thereafter. Their norms before stopping are at most \(0.0021wg\) and \(2wg\) respectively, by writing \(A_s-wP=(\lambda_s-w)P+\lambda_s(P_s-P)\). Thus the probability the stopped integral exceeds \(wg\sqrt t/16\) in norm is at most \(256(0.0021^2+4\cdot2^{-q})<0.003\). The remaining failure probability is bounded by

\[  \frac{16}{wa\sqrt t}\mathbb E[|Y-U_{s_{i+H}}|
                        \mid\text{history}].\]

Multiply by \(w\) and sum in expectation. Use \(1/K\le16d^2/b^2\) in (2). For exits the expected stopped increase is at most the expected increase up to the deadline conditionally on the start, and these deterministic windows overlap at most \(H\) times. Thus after absorbing \(0.3\) on the left, the sum in (1) is bounded by

\[ HW+\frac1{0.7}\left(
 \frac{4\cdot10^{14} W\log M}{b^2}
 +\frac{10^{10}HW}{a^2}
 +\frac{16000JW2^{-H/2}}a\right).\]

The first term covers checkpoints without a full window. Now \(H\le30\log(enJ)\) and \(b\le\sqrt n\) give (1).\end{namedproof}

\section{One explicit graph for every rank in the maximum norm}\label{sec:6}

\begin{statementblock}{Corollary}{flats}{Simultaneous affine ranks}

Keep the same grid without padding. For every \(1\le r\le n\), any placement fixing the terminals in \(\mathbb R^n\) with image on at most \(L\) affine flats of dimension at most \(r\) costs at least \(\sqrt{n/r}/100\) in maximum norm.

\end{statementblock}

\begin{namedproof}{Corollary}{flats}{Proof}

Clip each coordinate to the cube. Cost cannot increase, and each flat splits into at most \(3^n\) flats by fixing the clipping pattern. Apply the trace bound with \(M\le3^nL\). This single graph has size \(L^{O(n)}\). The terminal prices here use the maximum norm throughout.\end{namedproof}

\section{Sparse local laws even on reweighted graphs}\label{sec:7}

In the upper bound the product law can have very large support. We ask whether small supports would suffice. A local simulation of an undirected capacitated graph \(G\) in another graph \(H\) assigns each vertex \(x\) a probability \(\mu_x\) on \(V(H)\), fixing each terminal as a point mass. For each edge \(xy\) couple the two laws and route the coupled pairs times \(c_{xy}\) through \(H\). Let \(A\) be the aggregate congestion. This suffices to transfer every flow at cost \(A\) by sampling conditionally along its paths, as in \href{https://arxiv.org/pdf/1006.4536\#page=18}{Charikar, Leighton, Li and Moitra, Theorem 7}. Couplings on different edges need not have a common realization.

\begin{statementblock}{Theorem}{support}{The cost of sparse representations}

For all large \(k\), \(D=\log k/\log\log k\) and integers \(L\ge k\), \(1\le S\le L\), there is a connected rationally weighted graph \(G\) of maximum degree three on at most \(L^{O(D^2 S\log D)}\) vertices with \(k\) terminals. For every \(H\) on at most \(L\) vertices containing these terminals and every local simulation using at most \(s\le S\) representatives at each vertex, if every feasible demand of \(H\) routes in \(G\) at congestion \(B\), then

\[                 AB\gtrsim\sqrt{D/\log(es)} .\]

\prooflink{support}{Proof}\end{statementblock}

Thus even polynomially many representatives in \(D\) cannot ensure constant loss. Neither the capacities nor the topology of \(H\) are prescribed. The proof works with a common terminal price for all outputs, so convex mixtures of simulations with \(A=1\) and a common support cap obey the same lower bound. The claim does not assume that arbitrary forward flow domination admits a local simulation.

\subsection{One extra set of edges}\label{one-extra-set-of-edges}

\begin{namedproof}{Theorem}{support}{Proof}

Use the grid parameters \(n=\Theta(D),\delta,T\) and the three original edge rules. Increase the number of dyadic scales to \(J=Nh\), where

\[ h=32\lceil\log_2 n\rceil,\quad N=\lceil n S\log(eL)\rceil .\]

Here \(h\) denotes the spacing of selected checkpoints, not the cell width. Write \(\eta\) for the latter and still take the largest admissible width \(2/m\le 10^{-3}t_J^2/n\) with \(2\lceil\sqrt n\rceil\) dividing \(m\). For \(i=0,h,\ldots,(N-1)h\) put \(t=t_i=T2^{-i}\), \(v=t_{i+h}\). Starting with \(X=X_{T-t}\) on the Brownian path of the grid proof, form two final positions

\[ X+\sqrt{t-v}\,Z+\sqrt v\,G,\qquad
 X+\sqrt{t-v}\,Z'+\sqrt v\,G'.\]

Here \(Z,G,G'\) are independent standard Gaussian vectors independent of the past. Flip the sign of each \(Z_j\) with \(|Z_j|\le2\) to obtain \(Z'_j\) and leave larger coordinates unchanged. In particular \(Z'\) also has the standard Gaussian law. Reflect both positions into the cube as before. Add an edge between the two cells with capacity equal to its probability divided by \(N\sqrt t\). Sum over the checkpoints and round the new capacities up within a factor two to rational values. The number of edges is at most quadratic in the number of vertices.

These edges cost \(O(1)\) in the original placement. Reflection is nonexpansive, \(|Z-Z'|_\infty\le4\) and the remaining displacement has expected maximum norm at most \(2\sqrt{nv}\). Rounding to cell centers adds at most \(\eta\). Padding and degree reduction work unchanged. This gives the stated size.

\subsection{What a cheap simulation would imply}\label{what-a-cheap-simulation-would-imply}

Price the original terminals by maximum norm distances. Work before padding. By placement duality an optimal placement \(p\) of \(H\) in the cube costs at most \(O(B)\) since the original placement costs \(O(1)\). The total cost \(C\) on the grid with edge distances given by the earthmover distance between \(\mu_x,\mu_y\) for ground distance \(\|p(u)-p(v)\|_\infty\) is at most \(O(AB)\). Indeed use the routed couplings and the triangle inequality. For a degree-reduced graph use the root laws and the same tree argument in earthmover distance.

The barycenters \(f(x)=\sum_u\mu_x(u)p(u)\) therefore cost at most \(C\) in maximum norm. Assume \(C\le\sqrt n/100\), since otherwise the bound follows. In the notation of the grid proof we have \(W=2\sqrt n(C+10^{-3})\), \(\mathbb E|A_{s_J}|\le W\) and

\[ \mathbb E\operatorname{tr} A_{s_i}\ge n/2,\qquad
 \mathbb E|Y-U_{s_i}|\le10W\sqrt{t_i}.\]

Here \(s_i=T-t_i\), \(U_s=u_{T-s}(X_s)\), \(A_s=Du_{T-s}(X_s)\) and \(Y=f(X_T)\), extending the laws by reflection. Write \(Y'\) for the second final value in the coupling above. If \(R_i\) is the earthmover distance between the two final laws, then \(\sum_i\mathbb E R_i/\sqrt{t_i}\le NC\) on the selected checkpoints.

\subsection{The direction must be paid for}\label{the-direction-must-be-paid-for}

Condition on the path to \(s_i\). Write \(A=A_{s_i}\), \(w=|A|\) in Frobenius norm and \(b=\operatorname{tr} A/w\), zero if \(w=0\). Only \(b\ge 1000\) needs attention. Put \(P=A/w\), and let \(Q\) be orthogonal projection off a first left singular vector of \(P\). Then \(d=|QP|\ge(b-1)/\sqrt n\) by Cauchy-Schwarz. In this argument \(A\) denotes the matrix, not the congestion.

Let \(\xi=(Z-Z')/2\). Its coordinates are independent and centered, bounded by two and of variance at least \(1/2\). With conditional probability at least \(0.99\),

\[            \langle \xi,QA\xi\rangle\ge bw/4 .\]

Indeed \(\operatorname{tr}(QA)\ge(b-1)w\) and the variance of the quadratic form is at most \(32w^2\) by expanding the square.

For both paths linearly predict the value at \(s_{i+h}\) by adding \(A\) times the displacement to \(U_{s_i}\). Realize the two increments using Brownian bridges to their Gaussian endpoints, so each path has its correct conditional law. Stop each path at \(s_{i+h}\) or when the gradient norm \(\lambda\) or direction \(\widetilde P\) exits

\[   |\lambda-w|<\varepsilon w a/d,\qquad
   |\widetilde P-P|<\varepsilon a,\qquad
   a=b/(2\sqrt n),\quad\varepsilon=10^{-6}.\]

If \(p_i\) is one path\textquotesingle s conditional exit probability, then

\[  w a^2 p_i\lesssim
      \mathbb E_i(\lambda_{s_{i+h}}-w).\]

Indeed throughout the stopped interval \(d(\widetilde P)\ge d/2\). The Hessian estimate of the grid proof bounds the expected squared gradient change by \(O(w/d^2)\) times the expected norm increase. For the projection perpendicular to the initial matrix \(P\) in Frobenius space the factor is \(O(w)\), using \(|\widetilde P-P|\le\varepsilon a\le\varepsilon d\). The two exit thresholds now give the display by the stopped isometry and submartingale property.

Before exit the projected matrix error is at most \(3\varepsilon w a\) since \(|QP|=d\). By the stopped isometry the projected error of either prediction exceeds \(10^{-3}w a\sqrt t\) with probability at most \(10^{-4}\), counting exits separately. For the residual from \(s_{i+h}\) to the end put \(e_i=\mathbb E_i|Y-U_{s_{i+h}}|\). Both paths have the same conditional expectation of this error. Use Markov\textquotesingle s inequality at the same threshold. Since \(|\xi|\le2\sqrt n\) and the predicted difference is \(2\sqrt{t-v}\,A\xi\), we obtain

\[ \Pr_i\{\langle\xi,Q(Y-Y')\rangle\ge bw\sqrt t/4\}
 \ge 0.98-2p_i-O(e_i/(wa\sqrt t)).\]

Let \(F,F'\) denote the supports of the two laws. Put \(I_i=I_i(F;Z)\) for conditional mutual information given the past. Under conditional independence of \(Z,F,F'\) with the same marginals, the probability that some \(u\in F,u'\in F'\) satisfies

\[ |\langle \xi,Q(p(u)-p(u'))\rangle|
 >100\sqrt{n\log(es)}\ \|p(u)-p(u')\|_\infty\]

is at most \(0.01\), by Hoeffding and the \(s^2\) choices. Under the true law the relative entropy from that product is exactly \(2I_i\). Indeed the supports are conditionally independent given \(Z\) and the past, because the final tails are independent. The sign flip is invertible and measure preserving, so both information terms are equal. By Pinsker the true probability is at most \(0.02+100I_i\).

Outside this event average the displayed inequality in the opposite direction over an optimal transport plan. The resulting upper bound on the projected displacement is \(100\sqrt{n\log(es)}R_i\). Combining both probability bounds and multiplying by \(bw\) gives

\[ bw\lesssim\sqrt{n\log(es)}\,\mathbb E_i R_i/\sqrt t
       +bw(p_i+I_i)+\sqrt n\,e_i/\sqrt t .                 \tag{3}\]

\subsection{Sum the information once}\label{sum-the-information-once}

There are at most \((eL)^s\) possible supports. The weighted entropy argument for (2) in the gradient proof gives

\[          \sum_i\mathbb E[w d^2 I_i]\lesssim W s\log(eL).\]

Use one residue class of checkpoints spaced \(h\) apart, instead of all twenty classes there. The variable \(Z\) is read from the next path segment, so its information can only be smaller.

On the selected event \(b\ge1000\) we have \(b\le4na^2\) and \(b\le4nd^2\). Thus the exit term in (3) costs \(O(nW)\) by telescoping and the information term costs \(O(nWs\log(eL))\). The errors cost \(O(NW)\) since \(\mathbb E e_i\le10W\sqrt v\). On the complementary event use \(\operatorname{tr}A\le1000w\). Summing and using \(N\ge n s\log(eL)\) gives

\[         Nn/2\lesssim NW+N\sqrt{n\log(es)}\,C.\]

Absorb the \(10^{-3}\sqrt n\) contribution for large \(n\). This proves the lower bound. For deterministic laws the original grid is smaller. For laws with arbitrary real weights, paying for the number of directions rather than their linear span is what gives the logarithm of the support size.\end{namedproof}

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed the arguments, examined related work and drafted the manuscript. Separate AI readers examined the central arguments. The work has not undergone external peer review or formal verification. Human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}